\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,bm}
\usepackage{graphicx,booktabs,enumitem,microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}

\DeclareMathOperator{\artanh}{artanh}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\RE}{Re}
\newcommand{\T}{\mathbb{T}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\SUo}{\mathrm{SU}(1,1)}
\newcommand{\SUt}{\mathrm{SU}(2)}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\fs}{\kappa}
\newcommand{\dd}{\,\mathrm{d}\mu}

\title{Stability of the Nonlinear Fourier Transform\\ and Sparse Recovery from Random Samples}
\author{Mohamed Akrout}
\date{December 29, 2026}

\begin{document}
\maketitle

\begin{abstract}
The nonlinear Fourier transform of type $\SUo$ maps a sequence of local reflection coefficients $F_k$ to the reflection spectrum of a layered medium, with all multiple reflections included. Let $A=\sum_k\artanh\abs{F_k}$ be the total strength. We determine the best Lipschitz constant of the inverse map, from $L^2$ to $\ell^2$, on sequences of strength at most $A$. It is
\[
 \kappa(A)=\Bigl[\frac{1-q+q^2+(1-q)\sqrt{1+q^2}}{q^2}\Bigr]^{1/2},\qquad q=\sech^2A,
\]
which lies between $\cosh^2A$ and $\sqrt2\cosh^2A$. It does not depend on the length of the sequence or on the number of reflectors, and it is approached by small changes on the two sides of a single strong reflector.
We then ask how many random samples of the spectrum determine a sequence with at most $K$ nonzero entries among $N$ positions. For each fixed strength, a number of samples of order $K\log^4N$ suffices, with noise amplification at most $2\cosh^6A$; for weak reflectors this is a restricted isometry property, as in linear compressed sensing. A sample count that does not depend on the strength is also possible, at a price: with $CK\log N$ samples the amplification is at most $C\sqrt K\,e^{12A}4^\omega$, where $\omega$ is free of the strength but can be as large as twice the span of the reflectors or exponential in $K$; with $CK^2\log N$ samples it is at most $\exp(C(A+1)K)$.
The exact constant comes from an identity for each layer, which reduces the problem to an extremal problem with four real variables that can be solved. The sampling theorems use Jensen's formula and a chain of hybrid sequences. We illustrate the results with decoders and a public measurement of a microstrip line with three impedance steps.
\end{abstract}

\section{Introduction}

How stably does the reflection spectrum of a layered medium determine the medium, and how much of the spectrum is needed? A wave sent into a layered medium returns as a superposition of echoes. The first-order echoes, one per interface, form the ordinary Fourier transform of the reflection coefficients. The others bounce several times between interfaces, and there are infinitely many of them. Written as a ratio of two polynomials, the spectrum of $K$ interfaces in general position has $2^{K-1}$ terms in its numerator alone. So it is far from sparse in the usual sense even when the medium is simple.

Compressed sensing says that a $K$-sparse sequence of length $N$ is determined, stably, by about $K$ random samples of its Fourier transform, up to logarithmic factors \cite{CRT06,RV08}. Does this survive multiple scattering? A common approach is to ignore the higher echoes (the Born approximation), which is justified only for weak reflectors. We treat the exact map.

\paragraph{The model.}
Let $F=(F_0,\dots,F_{N-1})$ be complex with $\abs{F_k}<1$ and at most $K$ nonzero entries. Let $z$ range over the unit circle $\T$ with normalized arc length $\mu$, and put
\begin{equation}\label{eq:rec}
 r_N=0,\qquad r_k(z)=\frac{F_k+z\,r_{k+1}(z)}{1+\overline{F_k}\,z\,r_{k+1}(z)},\qquad r_F=r_0 .
\end{equation}
The data are values of $r_F$. To first order $r_F(z)\approx\sum_kF_kz^k$. This is the discrete nonlinear Fourier transform of scattering theory, of type $\SUo$, and the classical layer-stripping model \cite{BLK83,YK14}. The $F_k$ are also the Verblunsky coefficients of orthogonal polynomials on the unit circle \cite{Sim05}. What carries over to the version of type $\SUt$, which describes spin rotations and quantum signal processing, is stated in Section~\ref{sec:su2}.

We measure strength by $A(F)=\sum_k\artanh\abs{F_k}$. For two sequences put
\[
 h=F-G,\qquad d(z)=\abs{r_F(z)-r_G(z)},\qquad A=\max(A(F),A(G)).
\]
All bounds below remain valid if $A$ is replaced by a common upper bound for the two strengths. We write $\norm{d}_{L^2}$ for the norm in $L^2(\mu)$, and $\norm d_M=(\frac1M\sum_md(z_m)^2)^{1/2}$ for its sampled version. ``Noise amplification'' is the best constant $c$ in $\norm{F-G}_2\le c\,\norm d$ over the sequences considered. If data are known up to a root-mean-square error $\sigma$, any sequence of the class that fits them to that accuracy is then within $2c\sigma$ of the truth.

\paragraph{Results.}
Table~\ref{tab:regimes} collects the regimes. Constants $C$ are absolute.

\begin{table}[h]
\centering
\caption{Stability of $K$-sparse sequences of strength at most $A$. Here $\omega=\min\{2s,\,2^{2K-1}-1\}$, with $s$ the distance between the first and the last position used.}
\label{tab:regimes}
\begin{tabular}{lll}
\toprule
Data & Noise amplification at most & Source\\
\midrule
Full spectrum & $\kappa(A)\le\sqrt2\,\cosh^2A$, best possible & Theorem~\ref{thm:full}\\
$Ce^{28A}K\log^4N$ random samples & $2\cosh^6A$ & Theorem~\ref{thm:rip}\\
$CK\log^4N$, if $A\le\frac14$ & $2$ & Proposition~\ref{prop:weak}\\
$CK\log N$, any $A$ & $C\sqrt K\,e^{12A}\,4^{\omega}$ & Theorem~\ref{thm:sampling}\\
$CK^2\log N$, any $A$ & $\exp(C(A+1)K)$ & Theorem~\ref{thm:sampling}\\
\midrule
Any data, any decoder & at least $\cosh^2A$ in the worst case & Proposition~\ref{prop:price}\\
\bottomrule
\end{tabular}
\end{table}

Four remarks on what this does and does not say.
\begin{itemize}[leftmargin=1.5em]
\item \emph{For the full spectrum the price of strength is known exactly.} It is $\cosh^2A$ up to a factor between $1$ and $\sqrt2$. In particular $K$ does not multiply $A$ in the exponent. This also holds, with larger exponents, for random samples at fixed strength and with $CK\log N$ samples. Only the last upper bound of the table has the product $AK$.
\item \emph{Does strength cost samples?} Not if one accepts a large amplification: the last two upper bounds use a number of samples free of $A$. If the amplification is to stay free of $K$ and $N$, our bounds do let the number of samples grow with $A$, and we do not know whether that is necessary. The factor $e^{28A}$ exceeds $10^{12}$ at $A=1$. Only the scaling of Theorem~\ref{thm:rip} in $K$ and $N$ is meaningful, not its constants.
\item \emph{A sample count that is free of strength comes at a cost.} With $CK\log N$ samples our bound contains $4^\omega$. For $K=8$ and $N=128$, $\omega$ can be $254$. This factor is present even for weak reflectors, so in this regime the guarantee is much weaker than what linear compressed sensing provides with a few more logarithms. We do not know whether it is needed.
\item \emph{That the count is of order $K$ is not surprising in itself}: it matches the number of unknowns, and exact uniqueness needs only about twice that number \cite{APSS26}. The content is stability that is explicit and uniform over sparse sequences.
\end{itemize}
We also show that any fraction of corrupted samples below one half is tolerated (Theorem~\ref{thm:corrupt}), give decoders (Theorem~\ref{thm:peel}, Section~\ref{sec:decoder}), and test them on public measurements (Section~\ref{sec:data}).

\paragraph{Related work.}
\emph{Finite measurements for analytic inverse problems.} Table~\ref{tab:prior} compares the closest results. Alberti, Poletti, Sanna and Santacesaria \cite{APSS26} prove that for analytic problems with $n$ parameters, $2n+1$ random measurements give uniqueness almost surely, also for sparse unknowns; they state that stability is not established. Alberti, Sanna and Santacesaria \cite{ASS26} add Lipschitz stability on compact subsets of smooth manifolds, with random constants on which no bound is given; a class of sparse vectors is a union of subspaces and is covered for uniqueness. C\^arstea \cite{Car26} derives H\"older stability on compact sets from uniqueness by \L{}ojasiewicz inequalities, without explicit exponent, constant or number of measurements. At every strength, uniqueness for the present map is an instance of \cite{APSS26}.

\begin{table}[h]
\centering
\caption{Closest general results, and this paper for the map \eqref{eq:rec}.}
\label{tab:prior}
\begin{tabular}{lcccc}
\toprule
 & Uniqueness & Stability & Explicit constant & Stable uniformly over sparse sets\\
\midrule
\cite{APSS26} & yes & no & -- & --\\
\cite{ASS26} & yes & Lipschitz & no & no\\
\cite{Car26} & assumed & H\"older & no & no\\
This paper & yes & Lipschitz & yes & yes\\
\bottomrule
\end{tabular}
\end{table}

\emph{Nonlinear compressed sensing.} General theories assume that the map, or its linearizations, satisfy a condition of restricted isometry type \cite{Blu12,EFS14}; recent work treats uniform recovery for several random observation models \cite{ABC26}. They do not verify such a condition for a scattering map. Theorem~\ref{thm:rip} does this.

\emph{Inverse scattering.} Multiple scattering between sparse scatterers has been handled exactly by solving for the product of the scatterer strength and the local field \cite{Fan10,CMP14}. That product is common to all receivers at one frequency. With one receiver and many frequencies it changes with every sample, so the device is not available here. For cables, Wang et al.\ \cite{WLJZM20} prove recovery of separated point faults from a low-frequency band under the Born approximation, and Cozza \cite{Coz19} identifies a fault's severity and length from low-frequency data. The inverse scattering method has been validated experimentally for distributed line impedance \cite{LZS15}. In terahertz metrology a few chosen frequencies suffice in practice for multilayer thickness \cite{Jac25,Sch25}, using a transfer-matrix model in \cite{Jac25}; we are not aware of a recovery guarantee in that setting.

\emph{Stability of the transform.} Alexis, Mnatsakanyan and Oganesyan \cite{AMO26} show for $\SUt$ that \emph{no} uniform Lipschitz bound from $L^2$ to $\ell^2$ holds for the inverse transform on square-summable sequences. Theorem~\ref{thm:full} is for the other group and assumes a bound on $\sum\artanh\abs{F_k}$; since $\fs(A)\ge\cosh^2A$, for $\SUo$, too, no constant can be uniform when this sum is unbounded. Bessonov and Gubkin \cite{BG24} work with $\SUo$ and control only $\sum\log(1-\abs{F_k}^2)$. They bound each coefficient separately, on circles of radius $\rho<1$, with a loss $\rho^{-n}$ at depth $n$, and show that, in the metrics they use, uniform continuity fails in that larger class. Ni, Sarkar, Ying and Lin \cite{Ni25} prove a local Lipschitz bound for $\SUt$ and sequences of length $n$, in other norms, with a constant that contains $(3n)^n$. The constant in Theorem~\ref{thm:full} does not depend on the length. For smooth one-dimensional media and full bands of growing width, stability estimates uniform in the bandwidth were obtained recently \cite{MED26}; that setting excludes the point-like reflectors studied here. We have not found the constant of Theorem~\ref{thm:full}, or its order, in the literature. The convergence of the transform for sparse data is studied in \cite{Den26}.

\emph{Integrable lattices.} The map \eqref{eq:rec} is also the scattering transform of the defocusing Ablowitz--Ladik lattice. Chen, Fan and He \cite{CFH22} show that potentials in a weighted $\ell^2$ space correspond to reflection coefficients in a Sobolev space on the circle, in both directions; a later paper \cite{CFH22b} states that the two maps are Lipschitz between such spaces. These results need weights and smoothness and give no explicit constant. Theorem~\ref{thm:full} needs no smoothness of the data, but a bound on the strength.

\emph{Sparse polynomials.} Bounds for the Mahler measure in terms of the number of monomials \cite{DS17,AV19} enter Theorem~\ref{thm:mean}. The Tur\'an--Nazarov inequality (see \cite{FY11}) and Lawton's theorem \cite{Law83,Dob17} estimate the set where a sum of few exponentials is small. Applied to the numerator of $r_F-r_G$, which has up to $2^{2K-1}$ terms, they lose a factor exponential in that number, that is, doubly exponential in $K$, as Theorem~\ref{thm:mean} does through $\omega$. The chain of hybrids in Section~\ref{sec:hybrid} avoids this for sets of measure $1/K$.

\section{Main results}\label{sec:main}

\subsection{The full spectrum, and random samples at fixed strength}

\begin{theorem}[Full spectrum]\label{thm:full}
Let $A>0$. The best constant $\fs(A)$ in
\[
 \norm{F-G}_2\ \le\ \fs(A)\,\norm{r_F-r_G}_{L^2},\qquad A(F),A(G)\le A,
\]
over all finitely supported $F$, $G$, is
\begin{equation}\label{eq:kappa}
 \fs(A)=\Bigl[\frac{1-q+q^2+(1-q)\sqrt{1+q^2}}{q^2}\Bigr]^{1/2},\qquad q=\sech^2A .
\end{equation}
\end{theorem}
Equivalently, $\fs(A)^2$ is the largest eigenvalue of the matrix \eqref{eq:matrix}. We have $\cosh^2A\le\fs(A)\le\sqrt2\cosh^2A$, since the bracket in \eqref{eq:kappa} times $q^2$ lies between $1$ and $2$, and $\fs(A)/\cosh^2A\to\sqrt2$ as $A\to\infty$. No sparsity is assumed. The proof is in Section~\ref{sec:exact}.

\emph{Infinite sequences.} The theorem holds with the same constant for all sequences $(F_k)_{k\ge0}$ with $\sum_k\artanh\abs{F_k}\le A$. By Lemma~\ref{lem:lip} the spectra of the truncated sequences converge uniformly on $\T$; the limit is $r_F$, and both sides of the inequality pass to the limit.

\begin{proposition}[Both directions]\label{prop:bilip}
If $F$ and $G$ have strength at most $A$, then
\[
 \fs(A)^{-1}\norm{F-G}_2\ \le\ \norm{r_F-r_G}_{L^2}\ \le\ \cosh^2A\,\cosh3A\;\norm{F-G}_2 .
\]
So the transform is bi-Lipschitz from $\ell^2$ to $L^2$ on each ball of strength. The left constant is best possible. We do not know the best right one.
\end{proposition}
\begin{proof}
The left side is Theorem~\ref{thm:full}. By Lemma~\ref{lem:atoms} the numerator $P$ of $r_F-r_G=P/(Q_FQ_G)$ has $\norm P_{L^2}\le\cosh3A\,\norm{F-G}_2$, and $\abs{Q_FQ_G}\ge\sech^2A$ by \eqref{eq:Q}.
\end{proof}

\begin{theorem}[Random samples at fixed strength]\label{thm:rip}
There is an absolute constant $C$ such that the following holds. Let $A\ge0$, $1\le K\le N$, $N\ge2$, and let $z_1,\dots,z_M$ be independent and uniform on $\T$ with
$M\ge Ce^{28A}K\log^4(Ne^{A})$.
With probability at least $1-1/N$, for all $K$-sparse $F$, $G$ of strength at most $A$,
\[
 \frac{1}{2\cosh^6A}\,\norm{F-G}_2\ \le\ \norm{r_F-r_G}_M\ \le\ 2e^{5A}\,\norm{F-G}_2 .
\]
\end{theorem}

\begin{proposition}[Weak reflectors]\label{prop:weak}
Suppose the matrix $M^{-1/2}(z_m^k)_{m,k}$ has restricted isometry constant at most $\frac14$ at order $2K$. This holds with probability at least $1-1/N$ for $M\ge CK\log^4N$ random frequencies. If $A\le\frac14$, then for all $K$-sparse $F$, $G$ of strength at most $A$,
\[
 \tfrac12\norm{F-G}_2\le\norm{r_F-r_G}_M\le\tfrac32\norm{F-G}_2 .
\]
\end{proposition}

So at each fixed strength the exact map satisfies a nonlinear restricted isometry property inherited from the Fourier matrix, with constants free of $K$ and $N$, and the linear theory is recovered for weak reflectors.

\subsection{A sample count free of strength}
Let $s$ be the distance between the first and the last position used by $F$ or $G$, and
\[
 \omega=\min\{2s,\;2^{2K-1}-1\},\qquad D=4e^{4A},\qquad \beta=\log\bigl(1+D\cosh^2A\bigr)\le6A+2 .
\]

\begin{theorem}[Mean logarithmic separation]\label{thm:mean}
Let $F\ne G$ be $K$-sparse. Then
\[
 \int_\T\log d\dd\ \ge\ \log\norm h_2-\log\bigl(\fs(A)\cosh^2A\bigr)-\omega\log2 .
\]
\end{theorem}

\begin{theorem}[Separation on a set of prescribed measure]\label{thm:ball}
Let $F\ne G$ be $K$-sparse, $0<p<1$, and $E=\log\bigl(\sqrt{2K}\,D\,\fs(A)\cosh^2A\bigr)+\omega\log2$. Then $\mu\{d\ge\tau_p\norm h_2\}\ge p$, where
\[
 \tau_p=D\max\Bigl\{\sqrt{2K}\,\exp\Bigl(-\frac{E}{1-p}\Bigr),\ \exp\Bigl(-\frac{\beta}{p}\bigl[(1-p)^{-2K}-1\bigr]\Bigr)\Bigr\}.
\]
\end{theorem}
At $p=\frac12$ the first term gives $1/\tau_p\le8\sqrt{2K}\,e^{12A}4^{\omega}$. At $p=1/(2K)$ the second gives $1/\tau_p\le e^{6K\beta}$, without $\omega$.

\begin{theorem}[Random samples, any strength]\label{thm:sampling}
There is an absolute constant $C$ with the following property. Let $N\ge2$, $1\le K\le N$, $0<p<1$, and let $z_1,\dots,z_M$ be independent and uniform on $\T$ with
\[
 M\ \ge\ \frac Cp\,K\log\frac Np .
\]
With probability at least $1-1/N$, simultaneously for all $K$-sparse $F\ne G$ of any strength, at least $pM/2$ of the samples satisfy $d(z_m)\ge\tau_p\norm h_2$, where $\tau_p$ is computed with $A=\max(A(F),A(G))$.
\end{theorem}

\begin{corollary}[Stable recovery]\label{cor:rec}
On the event of Theorem~\ref{thm:sampling}, let $y_m$ satisfy $\bigl(\frac1M\sum_m\abs{y_m-r_F(z_m)}^2\bigr)^{1/2}\le\sigma$ with $F$ $K$-sparse and $A(F)\le A$. Every $K$-sparse $\hat F$ with $A(\hat F)\le A$ that fits the data equally well obeys
\[
 \norm{\hat F-F}_2\ \le\ \frac{2\sqrt2}{\sqrt p\,\tau_p}\;\sigma .
\]
With $CK\log N$ samples the factor is at most $32\sqrt{2K}\,e^{12A}4^\omega$. With $CK^2\log N$ samples it is at most $\exp(C(A+1)K)$.
\end{corollary}

\begin{theorem}[Corrupted samples]\label{thm:corrupt}
Let $0<\varepsilon<1/2$ and $M\ge C\varepsilon^{-2}K\log(N/\varepsilon)$. With probability at least $1-1/N$ the following holds for all $K$-sparse $F$, $\hat F$ with strength at most $A$. If each of them agrees with the data to within $\eta$ on all but at most $(\frac12-\varepsilon)M-1$ samples, then $\norm{\hat F-F}_2\le2\eta/\tau_{1-\varepsilon}$.
\end{theorem}
No method can tolerate a fraction of one half: an adversary may replace half of the samples of $F$ by those of $G$, and then $F$ and $G$ are equally consistent.

\subsection{The price of strength}
\begin{proposition}[Lower bounds]\label{prop:price}
Let $A>0$.

(a) \emph{Any data.} Let $F$ have the single entry $F_0=\tanh A$, and let $G$ be $F$ plus an entry $\epsilon$ at position $k\ge1$. Then
\[
 r_G(z)-r_F(z)=\frac{\epsilon z^k(1-F_0^2)}{1+F_0\epsilon z^k}.
\]
Hence no decoder and no choice of frequencies can guarantee a noise amplification below $\cosh^2A$ for strengths up to $A$.

(b) \emph{Full spectrum.} The constant in Theorem~\ref{thm:full} cannot be smaller than the right side of \eqref{eq:kappa}.
\end{proposition}
\begin{proof}
Since the bounds are continuous in $A$, it suffices to use signals whose strength exceeds $A$ by an amount that tends to $0$. (a) For $G$ the inner value at position $0$ is $z\,r_1=\epsilon z^k$. Insert it in \eqref{eq:rec} and subtract $F_0$. As $\epsilon\to0$ the data differ by $(1+o(1))\epsilon\sech^2A$ at every frequency. (b) Let $F$ have the single entry $t=\tanh A$ at position $1$, and add small entries $\epsilon_0$, $\epsilon_2$ at positions $0$ and $2$. To first order the data change by
\[
 \epsilon_0+z^2\bigl[(1-t^2)\epsilon_2-t^2\overline{\epsilon_0}\bigr].
\]
For real entries the map $(\epsilon_0,\epsilon_2)\mapsto(\epsilon_0,\,q\epsilon_2-(1-q)\epsilon_0)$ has determinant $q$ and squared Hilbert--Schmidt norm $2(1-q+q^2)$. The right side of \eqref{eq:kappa} is the inverse of its smallest singular value.
\end{proof}
The mechanism is not an effect of higher echoes alone. In (a) it is shadowing: a strong front reflector weakens everything behind it by transmission loss. In (b) a change behind the strong reflector also hides the echo, off that reflector, of a change in front of it.

\begin{figure}[t]
\centering\includegraphics[width=.82\linewidth]{figures/noise_amplification_vs_strength.png}
\caption{Noise amplification against total strength. Line: the exact worst case $\fs(A)$ for the full spectrum, Theorem~\ref{thm:full}. Diamonds: largest amplification of small changes found by an optimizer for the full spectrum, over signals with up to nine positions, all allowed to change. Grey: 200 random real signals per nominal strength ($0.05$ to $0.8$), $K=8$, $N=128$, $M=28$ uniform random frequencies; amplification is the inverse of the smallest singular value of the exact derivative with positions known and complex changes allowed. With so few frequencies it can exceed the line at small $A$.}
\label{fig:amp}
\end{figure}

Figure~\ref{fig:amp} compares $\fs(A)$ with computed values. For $A=0.3$, $1$, $1.5$, $2$ and $3$ an optimizer over small changes, run before the proof was found, gave $1.113$, $2.803$, $7.182$, $19.335$ and $142.638$, which are the values of $\fs(A)$ to three decimals. Pairs that are not close do better: over pairs with $\norm{F-G}_2\ge0.1A$ and three to five positions, the largest amplification found was $1.098$, $2.528$, $6.117$ and $15.699$ at $A=0.3$, $1$, $1.5$ and $2$. Typical signals behave far better: at nominal strength $0.6$ (median $A=5.7$) the median amplification is $14$, while $\cosh^2A$ is about $2\times10^4$.

\subsection{A decoder with a guarantee}
\begin{theorem}[A fast decoder with a guarantee]\label{thm:peel}
There is an absolute constant $C$ such that the following holds. Fix a $K$-sparse $F$ with $A(F)\le A$ and $\abs{F_k}\ge2\theta$ for every nonzero entry. Let $\Lambda=21e^{4A}$ and let $M$ uniform random samples of $r_F$ be given with errors at most $\eta$. If
\begin{equation}\label{eq:peelcond}
 \Lambda^K\Bigl(\eta+C\sqrt{\tfrac{\log N}{M}}\Bigr)<\tfrac12\theta e^{-2A},
\end{equation}
then with probability at least $1-1/N$ the following $O(MN)$ procedure returns the exact support of $F$, and its values to within the left side of \eqref{eq:peelcond}. For $k=0,1,\dots,N-1$, average the current samples $\hat r(z_m)$. If the average $\hat a$ satisfies $\abs{\hat a}<\theta$, set $\hat F_k=0$ and replace $\hat r$ by $\hat r/z$. Otherwise set $\hat F_k=\hat a$ and replace $\hat r$ by $z^{-1}(\hat r-\hat a)/(1-\overline{\hat a}\,\hat r)$.
\end{theorem}
For exact data the condition reads $M\ge C\theta^{-2}e^{C(A+1)K}\log N$. Unlike Theorem~\ref{thm:sampling}, this is a statement about one fixed signal.

\section{Proof of Theorem~\ref{thm:full}}\label{sec:exact}

The lower bound is Proposition~\ref{prop:price}(b). The upper bound has three parts: an identity for each layer, a comparison with a process that has only four real variables, and the exact solution of the extremal problem for that process.

\subsection{An identity for each layer}
On $\T$ let $P_0=0$, $Q_0=1$ and
\begin{equation}\label{eq:PQ}
 P_{k+1}=P_k+F_kz^k\overline{Q_k},\qquad Q_{k+1}=Q_k+F_kz^k\overline{P_k},\qquad \pi_k=\prod_{j<k}(1-\abs{F_j}^2).
\end{equation}
Then $\abs{Q_k}^2-\abs{P_k}^2=\pi_k$, both $P_k$ and $Q_k$ are polynomials in $z$, of degree at most $k-1$ for $k\ge1$, and $Q_k(0)=1$. We write $P_k^F$, $P_k^G$ and so on for the two sequences. Let $e=r_F-r_G$, $s_k=(\pi_k^F\pi_k^G)^{1/2}$ and
\[
 W_k=\frac{Q_k^FQ_k^G\,e+P_k^FP_k^G\,\bar e}{s_k},\qquad
 \rho_k=\frac{\overline{P_k^F}Q_k^G\,e+\overline{Q_k^F}P_k^G\,\bar e}{s_k}.
\]
A hat denotes Fourier coefficients on $\T$.

\begin{lemma}\label{lem:layer}
With $f=F_k$, $g=G_k$ and $c_k=\bigl[(1-\abs f^2)(1-\abs g^2)\bigr]^{-1/2}$,
\begin{align}
 W_{k+1}&=c_k\bigl[W_k+fz^k\rho_k+gz^k\overline{\rho_k}+fg\,z^{2k}\,\overline{W_k}\bigr],\label{eq:recW}\\
 \rho_{k+1}&=c_k\bigl[\rho_k+\bar fz^{-k}W_k+gz^k\overline{W_k}+\bar fg\,\overline{\rho_k}\bigr],\label{eq:recR}
\end{align}
and $\abs{W_k}^2-\abs{\rho_k}^2=\abs e^2$ on $\T$. Moreover
\begin{equation}\label{eq:read}
 h_k\Bigl(\frac{\pi_k^G}{\pi_k^F}\Bigr)^{1/2}=\widehat{W_k}(k)+f\,\widehat{\rho_k}(0),\qquad
 h_k\Bigl(\frac{\pi_k^F}{\pi_k^G}\Bigr)^{1/2}=\widehat{W_k}(k)+g\,\overline{\widehat{\rho_k}(0)} .
\end{equation}
\end{lemma}
\begin{proof}
The recursions follow by inserting \eqref{eq:PQ}, and $\abs{W_k}^2-\abs{\rho_k}^2$ by expanding: the mixed terms cancel. For the first identity in \eqref{eq:read} write $P$, $Q$ for $P^F_{k+1}$, $Q^F_{k+1}$. On $\T$, $r_F=(P+\overline Qu)/(Q+\overline Pu)$ with $u=z^{k+1}r^F_{k+1}$, where $r^F_{k+1}$ is as in \eqref{eq:rec}. So
\[
 \alpha_F:=Qr_F-P=\frac{\pi^F_{k+1}u}{Q+\overline Pu},\qquad \beta_F:=\overline Q-\overline Pr_F=\frac{\pi_{k+1}^F}{Q+\overline Pu}.
\]
Since $z^k\overline P$ is a polynomial and $\overline Pu=z\cdot z^k\overline P\cdot r^F_{k+1}$, and since $Q+\overline Pu=\prod_{i\le k}(1+\overline{F_i}z\,r^F_{i+1})$ has no zero in the closed disc, $\alpha_F$ and $\beta_F$ extend analytically to the disc, $\alpha_F$ vanishes to order $k+1$ at $0$, and $\beta_F(0)=\pi_{k+1}^F$. In the same way let $\alpha_G$, $\beta_G$ belong to $G$ and to the index $k$. Then $\alpha_G=\pi_k^GG_kz^k+O(z^{k+1})$ and $\beta_G(0)=\pi_k^G$. On $\T$ this gives $Qr_F=P+\alpha_F$, $P\,\overline{r_F}=Q-\overline{\beta_F}$, and the same for $G$, hence
\[
 Q^F_{k+1}Q^G_k\,e+P^F_{k+1}P^G_k\,\bar e=Q_k^G\alpha_F-Q^F_{k+1}\alpha_G-P_k^G\overline{\beta_F}+P_{k+1}^F\overline{\beta_G}.
\]
Take the coefficient of $z^k$. The first term contributes $0$, the second $-\pi_k^GG_k$, and the third $0$, because $P_k^G$ has degree less than $k$. In the fourth, $P^F_{k+1}$ has degree $k$ with leading coefficient $F_k$, so it contributes $F_k\pi^G_k$. The sum is $h_k\pi_k^G$. By \eqref{eq:PQ} the left side is $s_k(W_k+fz^k\rho_k)$. This is the first identity. Interchanging $F$ and $G$ changes $W_k$ into $-W_k$ and $\rho_k$ into $-\overline{\rho_k}$, which gives the second.
\end{proof}

\begin{lemma}\label{lem:zero}
Let $\gamma=\widehat{W_k}(k)$ and $\gamma'=\widehat{W_{k+1}}(k)$. Then $\abs{h_k}^2\le\frac12(\abs\gamma^2+\abs{\gamma'}^2)$.
\end{lemma}
\begin{proof}
Let $h_k\ne0$ and $R=\widehat{\rho_k}(0)$. By \eqref{eq:read} the numbers $r_1=\gamma+fR$ and $r_2=\gamma+g\overline R$ are positive multiples of $h_k$ with $r_1\overline{r_2}=\abs{h_k}^2$. Multiplying $\gamma,\gamma',f,g$ by the same unimodular number we may assume $r_1,r_2>0$. By \eqref{eq:recW}, $\gamma'=c_k[\gamma+fR+g\overline R+fg\overline\gamma]$. If $R=0$, then $r_1=r_2=\gamma$ and $\abs{\gamma'}\ge c_k(1-\abs{fg})\gamma\ge\gamma$. Let $R\ne0$. The numbers $fR$ and $g\overline R$ have the same imaginary part $-\operatorname{Im}\gamma$, so
\[
 fR=\abs R(\tau_1+i\sigma),\quad g\overline R=\abs R(\tau_2+i\sigma),\quad\gamma=p-i\sigma\abs R,\quad fg=(\tau_1+i\sigma)(\tau_2+i\sigma),
\]
with real $\tau_1,\tau_2,\sigma,p$. Put $s=\tau_1+\tau_2$, $m=1-\sigma^2+\tau_1\tau_2$ and $\Gamma=c_k^{-2}=(1-\sigma^2-\tau_1^2)(1-\sigma^2-\tau_2^2)\in(0,1]$. One checks $m^2=\Gamma+(1-\sigma^2)s^2$, and with it
\[
 \abs\gamma^2+\abs{\gamma'}^2-2r_1r_2=\frac{s^2}\Gamma\,p^2+\frac{2s(m-\Gamma)}\Gamma\,p\abs R+\Bigl[2\sigma^2-2\tau_1\tau_2+\frac{(1-\sigma^2)s^2}\Gamma\Bigr]\abs R^2 .
\]
The determinant of this quadratic form in $(p,\abs R)$ is $s^2(1-\Gamma)/\Gamma\ge0$, and its first coefficient is nonnegative. If $s=0$ it is $2(\sigma^2+\tau_1^2)\abs R^2$. So it is nonnegative in all cases.
\end{proof}

\subsection{A process with four variables}
Consider numbers $X,Y,a,b\ge0$ and $M\ge0$, starting from $(X,Y,a,b)=(1,0,0,0)$ and $M=0$, and two operations.
\begin{itemize}[leftmargin=1.5em]
\item A \emph{transfer} of $m\in[0,X^2]$ replaces $X^2$, $Y^2$, $M$ by $X^2-m$, $Y^2+m$, $M+m$.
\item A \emph{boost} by $(x,y)$, $x,y\ge0$, is the value at time $1$ of the linear flow
\begin{equation}\label{eq:boost}
 X'=xa+yb,\quad Y'=xb+ya,\quad a'=xX+yY,\quad b'=xY+yX .
\end{equation}
\end{itemize}
Boosts commute. With $c=\cosh x$, $s=\sinh x$, $\tilde c=\cosh y$, $\tilde s=\sinh y$, the new $X$ is $c\tilde cX+s\tilde sY+s\tilde c\,a+c\tilde s\,b$. Let $\mathcal J(A)$ be the supremum of $J=M+X^2$ at the end, over all finite sequences of these operations in which the boosts satisfy $\sum x\le A$ and $\sum y\le A$.

\begin{proposition}\label{prop:reduce}
If $F$, $G$ have strength at most $A$, then $\norm{F-G}_2^2\le\mathcal J(A)\,\norm{r_F-r_G}_{L^2}^2$.
\end{proposition}
\begin{proof}
If $e=0$, then $W_k=\rho_k=0$ for all $k$, and $h=0$ by \eqref{eq:read}. Otherwise divide $e$ and $h$ by $\norm e_{L^2}$; the relations of Lemmas~\ref{lem:layer} and~\ref{lem:zero} are homogeneous under positive factors. So let $\norm e_{L^2}=1$. Put $X_k^2=\sum_{n\ge k}\abs{\widehat{W_k}(n)}^2$, $Y_k^2=\sum_{n<k}\abs{\widehat{W_k}(n)}^2$ and
\[
 a_k^2=\sum_{n>0}\abs{\widehat{\rho_k}(n)}^2+\tfrac12\abs{\widehat{\rho_k}(0)}^2,\qquad
 b_k^2=\sum_{n<0}\abs{\widehat{\rho_k}(n)}^2+\tfrac12\abs{\widehat{\rho_k}(0)}^2 .
\]
Since $W_0=e$ is analytic in the disc and $\rho_0=0$, we have $(X_0,Y_0,a_0,b_0)=(1,0,0,0)$. Consider the sequences
\begin{gather*}
 \mathsf p=\bigl(\tfrac1{\sqrt2}\widehat{W_k}(k),\ \widehat{W_k}(k+n)\bigr)_{n\ge1},\qquad
 \mathsf q=\bigl(\tfrac1{\sqrt2}\overline{\widehat{W_k}(k)},\ \overline{\widehat{W_k}(k-n)}\bigr)_{n\ge1},\\
 \mathsf a=\bigl(\tfrac1{\sqrt2}\widehat{\rho_k}(0),\ \widehat{\rho_k}(n)\bigr)_{n\ge1},\qquad
 \mathsf b=\bigl(\tfrac1{\sqrt2}\overline{\widehat{\rho_k}(0)},\ \overline{\widehat{\rho_k}(-n)}\bigr)_{n\ge1}.
\end{gather*}
Their norms are those obtained from $X_k,Y_k,a_k,b_k$ by a transfer of $\frac12\abs{\widehat{W_k}(k)}^2$. Comparing coefficients in \eqref{eq:recW} and \eqref{eq:recR}, the same four sequences formed from $W_{k+1}$ and $\rho_{k+1}$, still with center $k$, are
\begin{gather*}
 \mathsf p_+=c_k(\mathsf p+f\mathsf a+g\mathsf b+fg\mathsf q),\qquad
 \mathsf q_+=c_k(\mathsf q+\bar f\mathsf b+\bar g\mathsf a+\bar f\bar g\mathsf p),\\
 \mathsf a_+=c_k(\mathsf a+\bar f\mathsf p+g\mathsf q+\bar fg\mathsf b),\qquad
 \mathsf b_+=c_k(\mathsf b+f\mathsf q+\bar g\mathsf p+f\bar g\mathsf a).
\end{gather*}
By the triangle inequality their norms are at most the result of the boost by $(\artanh\abs f,\artanh\abs g)$ applied to the norms of $\mathsf p,\mathsf q,\mathsf a,\mathsf b$. Finally, a transfer of $\frac12\abs{\widehat{W_{k+1}}(k)}^2$ turns the norms of $\mathsf p_+,\mathsf q_+$ into $X_{k+1},Y_{k+1}$.

Now run the process with these transfers and boosts for $k=0,1,\dots,N-1$. Boosts have nonnegative coefficients, and $\sqrt{X^2-m}$, $\sqrt{Y^2+m}$ increase with $X$ and $Y$. So by induction the variables of the process always dominate the corresponding norms, and in particular every transfer is allowed. The total transferred is $M=\frac12\sum_k(\abs{\widehat{W_k}(k)}^2+\abs{\widehat{W_{k+1}}(k)}^2)\ge\norm h_2^2$ by Lemma~\ref{lem:zero}.
\end{proof}

\subsection{The extremal problem: preparations}\label{sec:control}
\begin{proposition}\label{prop:control}
$\mathcal J(A)=\kappa(A)^2$, where $\kappa(A)$ is the right side of \eqref{eq:kappa}. The supremum is attained by one transfer at the beginning, followed by the boost $(A,A)$.
\end{proposition}
Theorem~\ref{thm:full} follows from Propositions~\ref{prop:reduce} and~\ref{prop:control}. The rest of this section proves Proposition~\ref{prop:control}. If the only transfer is the initial one, $X=\cos\theta$ and $Y=\sin\theta$ after it, and the total boost is $(x,y)$, then $J=\sin^2\theta+(\cosh x\cosh y\cos\theta+\sinh x\sinh y\sin\theta)^2$. This increases with $x$ and $y$. At $x=y=A$ its maximum over $\theta$ is the largest eigenvalue of
\begin{equation}\label{eq:matrix}
 \begin{pmatrix}\cosh^4A&\cosh^2A\sinh^2A\\\cosh^2A\sinh^2A&1+\sinh^4A\end{pmatrix}.
\end{equation}
Its trace is $2(1-q+q^2)/q^2$ and its determinant is $1/q^2$, with $q=\sech^2A$, so the eigenvalue is $\kappa(A)^2$. It remains to show that later transfers do not help.

\paragraph{Paths.} It is convenient to spread the operations over time. A \emph{path} is given by nondecreasing Lipschitz functions $x,y,\varphi$ on $[0,1]$ with $x(0)=y(0)=\varphi(0)=0$ and $x(1),y(1)\le A$. The state follows \eqref{eq:boost} with $\dot x,\dot y$ in place of $x,y$, plus the rotation
\[
 X'=-Y\dot\varphi,\qquad Y'=X\dot\varphi,\qquad M'=2XY\dot\varphi ,
\]
and we require $X\ge0$ throughout. A rotation is a transfer, so finite sequences are paths. Along every path
\[
 X^2+Y^2=1+a^2+b^2\ge1,\qquad (M+X^2)'=2X(a\dot x+b\dot y),
\]
$Y$, $a$, $b$ are nondecreasing, and a boost turns the angle of $(X,Y)$ at a rate of at most $\dot x+\dot y$. Hence $\varphi(1)\le\frac\pi2+2A$, and after a change of time all paths have a common Lipschitz constant. By the Arzel\`a--Ascoli theorem and the continuous dependence of linear equations on their coefficients, a path with the largest $J$ exists. Extra boosts at the end do not decrease $J$, so we may take $x(1)=y(1)=A$. Rotations after the last boost do not change $J$; we delete them and let the path end with the last boost, at a time again called $1$. Write $J_*$ for the maximum. Note $J_*\ge\kappa(A)^2>\cosh^2A$.

\begin{lemma}\label{lem:positive}
On a maximal path $a(1),b(1)>0$, and $X>0$ on $[0,1]$.
\end{lemma}
\begin{proof}
(i) Suppose $ab=0$ at time $t$. Since $a'=X\dot x+Y\dot y$, $b'=Y\dot x+X\dot y$ and $(X,Y)\neq0$, up to time $t$ only one of $\dot x$, $\dot y$ acts while $Y=0$, say $\dot x$; once $Y>0$ it no longer acts, and $\dot y$ acts only while $X=0$. Indeed $X\ge1$ while $Y=0$, so $\dot y$ cannot act then without making $b$ positive. Then $M+X^2$ grows only while $Y=0$, where $X=\cosh x$ and $a=\sinh x$. So $M+X^2\le\cosh^2A$ at time $t$. In particular $a(1),b(1)>0$ on a maximal path.

(ii) \emph{$X(1)>0$.} Suppose $X(1)=0$. For $\tau<1$ let $(\xi,\eta)$ be the boost remaining after $\tau$. Following the path up to $\tau$ and then using boosts only, one ends with
\begin{equation}\label{eq:tail}
 \tilde X\ \ge\ X(\tau)+a(\tau)\xi+b(\tau)\eta ,\qquad\text{so by maximality}\qquad \tilde X^2\le M(1)-M(\tau).
\end{equation}
If $X$ vanishes on an interval $[\tau,1]$ with $\tau<1$, then $M(1)=M(\tau)$, so $\tilde X=0$, which forces $a\xi=b\eta=Y\xi\eta=0$ at $\tau$ with $(\xi,\eta)\ne0$. Hence $ab=0$ at $\tau$, and $J_*=M(\tau)\le\cosh^2A$ by (i), a contradiction. Otherwise there are $\tau$ arbitrarily close to $1$ with $X(\tau)=\max_{[\tau,1]}X>0$. For these,
\[
 M(1)-M(\tau)=X(\tau)^2+\int_\tau^12X(a\dot x+b\dot y)\,\mathrm dt\le X(\tau)^2+2X(\tau)\bigl(a(1)\xi+b(1)\eta\bigr).
\]
With \eqref{eq:tail} and $a(1)-a(\tau),\,b(1)-b(\tau)\le C(\xi+\eta)$ we get $(a(\tau)\xi+b(\tau)\eta)^2\le CX(\tau)(\xi+\eta)^2$. Since $X(\tau)\to0$, one of $a(1)$, $b(1)$ is $0$, a contradiction.

(iii) \emph{$X>0$ before.} Let $t_0<1$ be the first zero of $X$. For small $\epsilon>0$ let $\tau$ be the last time before $t_0$ with $X=\epsilon$. As above, $\Delta:=M(t_0)-M(\tau)\le\epsilon^2+C\epsilon\int_\tau^{t_0}(\dot x+\dot y)\,\mathrm dt=o(\epsilon)$. Here and below $C$ may depend on the path but not on $\epsilon$. Omit the rotation on $[\tau,t_0]$. At $t_0$ the new state has $X\ge\epsilon$, and since $\int X\dot\varphi=\int\mathrm dM/2Y$ and $Y$ is bounded below near $t_0$, its other components are at least $(1-C\Delta)$ times the old ones. From $t_0$ on use the old boosts, and transfers $(1-C\Delta)^2\mathrm dM$. Because $(X+\delta)^2-m\ge(\sqrt{X^2-m}+\delta)^2$, the lead in $X$ persists, and the new path ends with $X\ge(1-C\Delta)X(1)+\epsilon$ and with $M$ at least the old value minus $C\Delta$. As $X(1)>0$ and $\Delta=o(\epsilon)$, $J$ has increased, a contradiction.
\end{proof}

\paragraph{Costates.} Fix a maximal path. For a time $t$ let $V=(V_X,V_Y,V_a,V_b)$ be the gradient of $J-M(t)$ with respect to the state at time $t$, with the controls after $t$ fixed. At the end $V=(2X,0,0,0)$. During boosts
\begin{equation}\label{eq:adj}
\begin{aligned}
 V_X'&=-(V_a\dot x+V_b\dot y),& V_Y'&=-(V_b\dot x+V_a\dot y),\\
 V_a'&=-(V_X\dot x+V_Y\dot y),& V_b'&=-(V_Y\dot x+V_X\dot y).
\end{aligned}
\end{equation}
Since a rotation preserves $M+X^2$, the vector $(V_X-2X,\,V_Y)$ is rotated together with $(X,Y)$. Put
\begin{gather*}
 \Phi=2XY-YV_X+XV_Y,\\
 H_x=aV_X+bV_Y+XV_a+YV_b,\qquad H_y=bV_X+aV_Y+YV_a+XV_b .
\end{gather*}
These are the first-order gains in $J$ from inserting a small rotation, a small boost in $x$, or a small boost in $y$ at time $t$. By Lemma~\ref{lem:positive} small insertions and deletions respect $X\ge0$. Maximality, also under moving a small boost from one time to another, gives constants $\nu_x,\nu_y$ with
\begin{equation}\label{eq:first}
\begin{gathered}
 \Phi\le0,\ \ \text{with equality on }\operatorname{supp}\mathrm d\varphi;\\
 H_x\le\nu_x,\ \ \text{with equality on }\operatorname{supp}\mathrm dx;\qquad H_y\le\nu_y,\ \ \text{with equality on }\operatorname{supp}\mathrm dy .
\end{gathered}
\end{equation}
Write $\partial_x,\partial_y,\partial_\varphi$ for the rates of change of a quantity along the path per unit of $x$, $y$, $\varphi$, and
\begin{align*}
 \Phi_x&=2(aY+bX)-bV_X+aV_Y+YV_a-XV_b,\\
 \Phi_y&=2(aX+bY)-aV_X+bV_Y+YV_b-XV_a,\\
 \Omega&=4ab+2aV_b-2bV_a-2\Phi .
\end{align*}
Direct differentiation gives
\begin{equation}\label{eq:rates}
\begin{gathered}
 \partial_x\Phi=\Phi_x,\quad\partial_y\Phi=\Phi_y,\quad\partial_\varphi\Phi=0,\qquad
 \partial_\varphi\Phi_x=H_x,\quad\partial_\varphi\Phi_y=H_y,\\
 \partial_\varphi H_x=-\Phi_x,\quad\partial_\varphi H_y=-\Phi_y,\qquad H_x,H_y\text{ do not change under boosts},\\
 \partial_y\Phi_x=\partial_x\Phi_y=2(X^2+Y^2+a^2+b^2),\qquad
 \partial_y\Phi_y=4\Phi+\Omega,\quad\partial_y\Omega=\partial_\varphi\Omega=0 .
\end{gathered}
\end{equation}
By symmetry $\partial_x\Phi_x=4\Phi+\Omega^*$, where $\Omega^*$ arises from $\Omega$ by exchanging $a$ with $b$ and $V_a$ with $V_b$. In particular
\begin{equation}\label{eq:diag}
 (\partial_x+\partial_y)^2\Phi=4\Phi+8ab+4(X^2+Y^2+a^2+b^2).
\end{equation}

\subsection{The extremal problem: no later transfers}
Suppose a maximal path has a rotation after a boost of positive size. We derive a contradiction. Let $T$ be the last point of $\operatorname{supp}\mathrm d\varphi$, and $(\xi,\eta)$ the boost remaining after $T$. Then $Y(T)>0$, and there are boosts before $T$.

\emph{Step 1: $\xi>0$ and $\eta>0$.} If $\xi=\eta=0$, then $T=1$, since the path ends with a boost. At time $1$ we have $\Phi=0$, $\Phi_x=2aY>0$ and $\Phi_y=2bY>0$. So $\Phi$ increases with every boost near the end, and $\Phi<0$ at all times just before $1$. By \eqref{eq:first} there is no rotation there, against $T=1$. If only $\xi>0$, the final value of $X$ is $X_1=X\cosh\xi+a\sinh\xi$ and $V_X=2X_1\cosh\xi$, $V_Y=0$ at $T$. So
\begin{equation}\label{eq:onlyx}
 \Phi=2Y(X-X_1\cosh\xi)<0,
\end{equation}
against $\Phi(T)=0$. The case $\eta>0=\xi$ is the same. Therefore at $T$
\[
 V=2X_1(\cosh\xi\cosh\eta,\ \sinh\xi\sinh\eta,\ \sinh\xi\cosh\eta,\ \cosh\xi\sinh\eta)
\]
has positive components.

\emph{Step 2: $V>0$, hence $H_x,H_y>0$, on $(0,T]$.} Let $\mu=V_Y(T)/Y(T)>0$, $\mathsf u=V_X-2X-\mu X$ and $\mathsf v=V_Y-\mu Y$. Both vanish at $T$, because $\Phi(T)=0$. Going back from $T$, as long as $V_a,V_b\geq0$, boosts give $\mathsf u'\le0$ and $\mathsf v'\le0$ by \eqref{eq:adj}. Rotations act only where $\Phi=0$, that is $X\mathsf v=Y\mathsf u$, and there $\mathsf v'=\mathsf u\dot\varphi=(X/Y)\mathsf v\dot\varphi$, $\mathsf u'=-\mathsf v\dot\varphi$. As long as $Y>0$, Gronwall's inequality gives $\mathsf v\ge0$ before $T$. By continuity $\mathsf v\ge0$ also at the time when $Y$ leaves $0$, and before that time there is no rotation, so $\mathsf v'\le0$ and again $\mathsf v\ge0$. Then $\mathsf u'\le0$ throughout, so $\mathsf u\ge0$. Thus $V_X>0$ and $V_Y\ge0$, and by \eqref{eq:adj} $V_a$ and $V_b$ can only be larger than at $T$. So the assumption $V_a,V_b\ge0$ persists back to time $0$, and $H_x\ge XV_a>0$, $H_y\ge XV_b>0$.

\emph{Step 3: at $T$, $\Phi_x\le0$ and $\Phi_y\le0$, not both zero.} After $T$ there are only boosts. They commute, so their order may be changed without changing $J$ or the values at $T$; the new path is also maximal, and $\Phi\le0$ holds along it. Starting with $x$, or with $y$, gives $\Phi_x\le0$ and $\Phi_y\le0$ at $T$. If both were zero, use $x$ and $y$ at equal rates after $T$: by \eqref{eq:diag} the function $\Phi$ has zero value, zero slope and positive second derivative at $T$, so it becomes positive, a contradiction.

By symmetry we may assume $\Phi_x(T)<0$.

\emph{Step 4: no $x$-boost before $T$.} Suppose there is one, and let $r\le T$ be the last point of $\operatorname{supp}\mathrm dx$ restricted to $[0,T]$. Since $\xi>0$ and boosts do not change $H_x$, $H_x(T)=\nu_x$. By continuity $\Phi_x<0$ near $T$; as $T\in\operatorname{supp}\mathrm d\varphi$ is the last such point, every interval $[t,T]$ contains rotation, and $\partial_\varphi H_x=-\Phi_x>0$ gives $H_x(t)<\nu_x$ for $t<T$ close to $T$. So $r<T$ by \eqref{eq:first}. On $[r,T]$ only $y$-boosts and rotations act, and by \eqref{eq:rates} and Step~2 both increase $\Phi_x$. Hence $\Phi_x\le\Phi_x(T)<0$ on $[r,T]$ and $H_x(r)<H_x(T)=\nu_x$, against $r\in\operatorname{supp}\mathrm dx$.

\emph{Step 5: $\Phi_y(T)=0$.} By Step 4 there are $y$-boosts before $T$. Let $r\le T$ be the last point of $\operatorname{supp}\mathrm dy$ restricted to $[0,T]$, so $H_y(r)=\nu_y$; also $H_y(T)=\nu_y$ since $\eta>0$. Suppose $\Phi_y(T)<0$. As in Step 4, $H_y<\nu_y$ just before $T$, so $r<T$. On $[r,T]$ only rotations act, they increase $\Phi_y$, so $\Phi_y<0$ there and $H_y(r)<H_y(T)$, a contradiction.

\emph{Step 6: conclusion.} On $[0,T]$ only $y$-boosts and rotations act, so $\Omega$ is constant there. At time $0$ we have $a=b=0$, hence $\Omega=-2\Phi(0)\ge0$. After $T$ use the $y$-boost $\eta$ first, then $\xi$. During the $y$-boost $\Omega$ is still constant and $\partial_y^2\Phi=4\Phi+\Omega$, with $\Phi=\Phi_y=0$ at $T$. So after a boost $t\in[0,\eta]$,
\[
 \Phi=\tfrac14\Omega\,(\cosh2t-1)\ \ge\ 0 .
\]
But at $t=\eta$ only the $x$-boost $\xi>0$ remains, and $\Phi<0$ by \eqref{eq:onlyx}. This contradiction proves Proposition~\ref{prop:control}, and with it Theorem~\ref{thm:full}. \qed

\section{Proofs for fixed strength}\label{sec:proofs1}

\subsection{Transfer matrices}\label{sec:transfer}
On $\T$ write
\[
 \prod_{k=0}^{N-1}\begin{pmatrix}1&F_kz^k\\\overline{F_k}z^{-k}&1\end{pmatrix}=\begin{pmatrix}\overline{Q_F}&P_F\\\overline{P_F}&Q_F\end{pmatrix},\qquad r_F=\frac{P_F}{Q_F}.
\]
A term of $P_F$ comes from an odd number of positions $i_1<i_2<\dots$ and carries the power $i_1-i_2+i_3-\cdots\ge i_1$. A term of $Q_F$ comes from an even number and carries $(i_2-i_1)+(i_4-i_3)+\cdots\ge0$. So $P_F$ and $Q_F$ are polynomials with at most $2^{K-1}$ terms each, $Q_F(0)=1$, and with $a=\sum\abs{F_k}\le A$ the sums of the absolute values of their coefficients are at most $\sinh a$ and $\cosh a$. Taking determinants, $\abs{Q_F}^2\ge\prod(1-\abs{F_k}^2)\ge\sech^2A$ on $\T$, since $\prod\cosh x_k\le\cosh\sum x_k$. Hence
\begin{equation}\label{eq:Q}
 \sech A\le\abs{Q_F}\le\cosh A\quad\text{on }\T .
\end{equation}
Put
\[
 P=P_FQ_G-P_GQ_F=(P_F-P_G)Q_G-P_G(Q_F-Q_G),\qquad r_F-r_G=\frac{P}{Q_FQ_G}.
\]

\begin{lemma}\label{lem:atoms}
Let $F$, $G$ be $K$-sparse of strength at most $A$. Then $P=\sum_\alpha c_\alpha\chi_\alpha\,p_\alpha$ on $\T$, where $\sum_\alpha\abs{c_\alpha}\le\cosh3A$, each $\chi_\alpha$ is a power of $z$, and each $p_\alpha$ or its conjugate is $\sum_{k\in I}h_kz^k$ for an interval $I$ depending on $\alpha$. All exponents that occur have modulus at most $5N$.
\end{lemma}
\begin{proof}
Let $M_k(F)$ be the factors and $T_{<k}$, $T_{>k}$ partial products. Telescoping, the difference of the two products is $\sum_kT^F_{<k}(M_k(F)-M_k(G))T^G_{>k}$. Its upper right entry is
\[
 P_F-P_G=\sum_k\bigl[(T^F_{<k})_{11}\,h_kz^k\,(T^G_{>k})_{22}+(T^F_{<k})_{12}\,\overline{h_k}z^{-k}\,(T^G_{>k})_{12}\bigr].
\]
Expand the partial products into monomials in the entries of $F$ and $G$. A fixed monomial occurs exactly for those $k$ that lie after some indices and before others, that is, for $k$ in an interval, and its coefficient and power of $z$ do not depend on $k$. The moduli of the coefficients add up to at most $\cosh^2A+\sinh^2A=\cosh2A$. In the same way $Q_F-Q_G$ gives at most $2\sinh A\cosh A=\sinh2A$. Multiplying by $Q_G$ and $P_G$ gives $\cosh2A\cosh A+\sinh2A\sinh A=\cosh3A$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:rip}}
Let $\delta$ be the restricted isometry constant of order $4K$ of the sampled characters $z^n$, $\abs n\le5N$. For trigonometric polynomials $p$, $q$ with at most $2K$ terms each and exponents in this range,
\[
 \Bigl|\frac1M\sum_mp(z_m)\overline{q(z_m)}-\int p\bar q\dd\Bigr|\le\delta\norm p_{L^2}\norm q_{L^2}.
\]
Each $\chi_\alpha p_\alpha$ in Lemma~\ref{lem:atoms} is of this kind, with norm at most $\norm h_2$. By bilinearity,
\begin{equation}\label{eq:transfer}
 \bigl|\norm P_M^2-\norm P_{L^2}^2\bigr|\le\delta\cosh^2(3A)\,\norm h_2^2 .
\end{equation}
By \eqref{eq:Q} and Theorem~\ref{thm:full}, $\norm P_{L^2}\ge\sech^2A\,\norm{r_F-r_G}_{L^2}\ge\sech^2A\,\fs(A)^{-1}\norm h_2$. Now
\[
 \fs(A)^2\cosh^4A\,\cosh^2(3A)\le2\,e^{14A}.
\]
If $\delta\le\frac14e^{-14A}$, then $\norm P_M^2\ge\frac12\sech^4A\,\fs(A)^{-2}\norm h_2^2$, and by \eqref{eq:Q}
\[
 \norm{r_F-r_G}_M\ge\sech^2A\,\norm P_M\ge\frac{\norm h_2}{\sqrt2\,\cosh^4A\,\fs(A)}\ge\frac{\norm h_2}{2\cosh^6A} .
\]
For the upper bound, $\norm{r_F-r_G}_M\le\cosh^2A\,\norm P_M\le\sqrt{1+\delta}\cosh^2A\cosh(3A)\norm h_2\le2e^{5A}\norm h_2$. The characters form a bounded orthonormal system. For such systems $\delta$ is as small as required, with probability at least $1-1/N$, when $M\ge C\delta^{-2}K\log^4(N/\delta)$ \cite{RV08,HR16,BDJR21}. \qed

\subsection{Proof of Proposition~\ref{prop:weak}}
As in Lemma~\ref{lem:atoms}, but separating the leading term $\sum_kh_kz^k$ of $P_F-P_G$, whose coefficient is $1$, restricted isometry with constant $\delta$ at order $2K$ gives
\[
 \Bigl\|P_F-P_G-\sum_kh_kz^k\Bigr\|_M\le\sqrt{1+\delta}\,(\cosh2A-1)\norm h_2,\qquad \norm{Q_F-Q_G}_M\le\sqrt{1+\delta}\,\sinh(2A)\norm h_2 .
\]
Since $r_F-r_G=\bigl[(P_F-P_G)-r_G(Q_F-Q_G)\bigr]/Q_F$, $\abs{r_G}\le\tanh A$ and $\tanh A\sinh2A=\cosh2A-1$, \eqref{eq:Q} yields
\[
 \frac{\sqrt{1-\delta}-2\sqrt{1+\delta}\,(\cosh2A-1)}{\cosh A}\,\norm h_2\le\norm{r_F-r_G}_M\le\cosh A\,\sqrt{1+\delta}\,(2\cosh2A-1)\,\norm h_2 .
\]
For $A\le\frac14$ and $\delta\le\frac14$ the constants are at least $0.56$ and at most $1.45$. \qed

\section{Proofs of the separation theorems}\label{sec:proofs2}

\subsection{Proof of Theorem~\ref{thm:mean}}
For a nonzero polynomial $P$ let $m(P)=\int_\T\log\abs P\dd$.

\begin{lemma}\label{lem:mahler}
If $P$ has degree $q$ and $T$ nonzero coefficients, then $\log\sup_\T\abs P\le m(P)+\min(q,T-1)\log2$.
\end{lemma}
\begin{proof}
The bound with $q$ is Mahler's: $\abs{c_i}\le\binom qie^{m(P)}$. For the bound with $T$ we show $\abs{c_i}\le\binom{T-1}ie^{m(P)}$ for $P=\sum_{i=0}^{T-1}c_iz^{m_i}$ with $m_0<\dots<m_{T-1}$, a known inequality \cite{AV19}. For $T=1$ it is clear. For $T\ge2$ we may take $m_0=0$ and put $q=m_{T-1}$. Mahler's inequality $e^{m(P')}\le q\,e^{m(P)}$ \cite{Mah61} applied to $P$ and to $z^q\overline{P(1/\bar z)}$, whose derivatives have $T-1$ terms, gives by induction $m_i\abs{c_i}\le q\binom{T-2}{i-1}e^{m(P)}$ and $(q-m_i)\abs{c_i}\le q\binom{T-2}ie^{m(P)}$. Add the two.
\end{proof}

Shifting all positions multiplies $r_F$ and $r_G$ by the same power of $z$, so we may assume that the first used position is $0$. Then $P_F$ and $Q_F$ have degree at most $s$, and $P=P_FQ_G-P_GQ_F$ has degree at most $2s$ and at most $2^{2K-1}$ terms. By \eqref{eq:rec}, $Q_F=\prod_k(1+\overline{F_k}z\,r_{k+1})$ has no zero in the closed disc, and $Q_F(0)=1$, so $\int\log\abs{Q_F}\dd=0$. With Lemma~\ref{lem:mahler} and \eqref{eq:Q},
\[
 \int_\T\log d\dd=m(P)\ \ge\ \log\sup\abs P-\omega\log2\ \ge\ \log\sup d-2\log\cosh A-\omega\log2 .
\]
Finally $\sup d\ge\norm d_{L^2}\ge\fs(A)^{-1}\norm h_2$ by Theorem~\ref{thm:full}. \qed

\subsection{Two lemmas}

\begin{lemma}[Lipschitz bound]\label{lem:lip}
If $\sum_k\artanh\max(\abs{F_k},\abs{G_k})\le2A$, then $\sup_\T d\le D\sum_k\abs{F_k-G_k}$ with $D=4e^{4A}$.
\end{lemma}
\begin{proof}
Change one coordinate at a time along a segment. Let $x_i=\artanh$ of the current modulus of coordinate $i$; along the path $\sum_ix_i\le2A$. When coordinate $k$ varies with inner value $u=z\,r_{k+1}$ fixed, the derivative of $(f+u)/(1+\bar fu)$ in direction $\zeta$ is
\[
 \frac{\zeta(1+\bar fu)-(f+u)u\bar\zeta}{(1+\bar fu)^2},\qquad\text{of modulus at most }\frac{4\abs\zeta}{(1-\abs f\abs u)^2}.
\]
Now $\abs u\le\tanh\sum_{i>k}x_i$, and $\tanh x\tanh y\le\tanh^2\frac{x+y}2$ because $\log\tanh$ is concave. Hence $(1-\abs f\abs u)^{-2}\le\cosh^4(\sigma/2)\le e^{2\sigma}$ with $\sigma=\sum_{i\ge k}x_i$. An outer layer $i<k$ is the map $w\mapsto(f_i+zw)/(1+\bar f_izw)$, whose derivative has modulus at most $(1-\abs{f_i}^2)/(1-\abs{f_i})^2=e^{2x_i}$. In total the derivative is at most $4\abs\zeta e^{2\sum_ix_i}\le4e^{4A}\abs\zeta$.
\end{proof}

\begin{lemma}[First difference]\label{lem:jensen}
Let $F$, $G$ agree below position $k$ and differ at $k$, with $\sum_{i<k}\artanh\abs{F_i}\le A$. Then $\int_\T\log d\dd\ge\log(\abs{F_k-G_k}\sech^2A)$.
\end{lemma}
\begin{proof}
For $\abs z\le1$ all $r_j$ are analytic with $\abs{r_j}<1$. At layer $k$ the difference is $F_k-G_k+O(z)$. Passing an outer layer $i<k$ multiplies a difference $w-w'$ by $z(1-\abs{F_i}^2)/[(1+\overline{F_i}zw)(1+\overline{F_i}zw')]$. So $z^{-k}(r_F-r_G)$ is analytic in the disc, continuous up to $\T$, and equals $c=(F_k-G_k)\prod_{i<k}(1-\abs{F_i}^2)$ at $0$, with $\abs c\ge\abs{F_k-G_k}\sech^2A$. Jensen's inequality gives $\int\log d\dd\ge\log\abs c$.
\end{proof}

\subsection{Hybrids}\label{sec:hybrid}
Let $k_1<\dots<k_n$, $1\le n\le2K$, be the positions where $F$ and $G$ differ. Put $y_j=\abs{h_{k_j}}$, $S_j=\sum_{i<j}y_i$ and $Y=\norm h_1=S_{n+1}$. Let $H_j$ equal $F$ below $k_j$ and $G$ from $k_j$ on, and let $d_j=\abs{r_F-r_{H_j}}$. Every coordinate of $H_j$ is one of $F$ or $G$, so Lemma~\ref{lem:lip} applies to all pairs below, and
\begin{equation}\label{eq:hyb}
 d_j\le d+DS_j,\qquad d_j\le D(Y-S_j)\le DY .
\end{equation}
Lemma~\ref{lem:jensen} applies to $F$ and $H_j$ at $k=k_j$. With $J=\cosh^2A$,
\begin{equation}\label{eq:jen}
 \log(y_j/J)\le\int_\T\log d_j\dd .
\end{equation}

\subsection{Proof of Theorem~\ref{thm:ball}}
\emph{First term.} By Lemma~\ref{lem:lip} and $\norm h_1\le\sqrt{2K}\norm h_2$, the function $L=\log(\sqrt{2K}D\norm h_2/d)$ is nonnegative. By Theorem~\ref{thm:mean} its mean is at most $E$. By Markov's inequality $\mu\{L>E/(1-p)\}\le1-p$. For $p=\frac12$ use $\fs(A)^2\cosh^4A\le2\,e^{8A}$.

\emph{Second term.} Let $\tau>0$ be such that $\mu\{d>\tau Y\}<p$. We show $\tau\ge\tau^*:=D\exp(-\frac\beta p[(1-p)^{-2K}-1])$. This suffices: then $\mu\{d>\tau Y\}\ge p$ for all $\tau<\tau^*$, and letting $\tau\uparrow\tau^*$ gives $\mu\{d\ge\tau^*Y\}\ge p$. Recall $Y\ge\norm h_2$.

Put $x_j=\tau/D+S_j/Y$. By \eqref{eq:hyb}, $d_j\le DYx_j$ off a set of measure less than $p$, and $d_j\le DY$ everywhere. If $x_j\le1$, then $\log x_j\le0$ and \eqref{eq:jen} gives
\[
 \log(y_j/J)\le\log(DY)+(1-p)\log x_j,\qquad\text{so}\qquad \frac{y_j}Y\le Bx_j^{1-p}.
\]
Hence $x_{j+1}=x_j+y_j/Y\le(1+B)x_j^{1-p}$, where $B=DJ$ and $\beta=\log(1+B)$. With $\ell_j=-\log x_j$ this reads $\ell_{j+1}\ge(1-p)\ell_j-\beta$ as long as $\ell_j\ge0$. Since $x_{n+1}>1$, there is a first index $j\le n+1$ with $\ell_j\le0$. If $j=1$ then $\tau\ge D$. Otherwise, after $j-1\le2K$ steps,
\[
 0\ge(1-p)^{j-1}\ell_1-\beta\,\frac{1-(1-p)^{j-1}}p ,
\]
so $\ell_1\le\frac\beta p[(1-p)^{-(j-1)}-1]\le\frac\beta p[(1-p)^{-2K}-1]$, which is $\tau\ge\tau^*$.

Finally, $(1-\frac1{2K})^{-2K}\le4$ for $K\ge1$, which gives the value $6K\beta$ quoted after the theorem. \qed

\section{Proofs of the sampling theorems}

\subsection{Counting}
Fix two supports of size at most $K$, and consider the sets
\[
 U=\{z\in\T:\ d(z)^2\ge t\norm h_2^2\},\qquad F,G\text{ on these supports},\ t>0 .
\]
The condition is $\abs{P_FQ_G-P_GQ_F}^2-t\norm h_2^2\abs{Q_FQ_G}^2\ge0$. For fixed $z$ the left side is a polynomial of degree at most $4K+3$ in the at most $4K$ real coordinates of $F$, $G$ and in $t$.

By Warren's theorem in the form of \cite[Cor.~2.1]{GJ95} (see also \cite{War68}), $m$ polynomials of degree at most $\delta$ in $v\le m$ real variables realize at most $(8e\delta m/v)^v$ sign vectors in $\{-,0,+\}^m$. We allow one spare parameter, used in Section~\ref{sec:su2}. With $v=4K+2$, $\delta=4K+3$ and $m=2M$, and at most $N^{2K}$ pairs of supports, the class cuts at most
\begin{equation}\label{eq:growth}
 \Pi(2M)\le N^{2K}(51M)^{6K}
\end{equation}
subsets from any $2M$ points, provided $M\ge2K+1$.

\subsection{Proof of Theorem~\ref{thm:sampling}}
The relative deviation inequality of Vapnik and Chervonenkis \cite{VC71,AST93} states that, for a class with growth function $\Pi$ and empirical measure $\mu_M$,
\[
 \Pr\Bigl\{\exists U:\ \frac{\mu(U)-\mu_M(U)}{\sqrt{\mu(U)}}>\rho\Bigr\}\le4\,\Pi(2M)\,e^{-M\rho^2/4}.
\]
If $\mu(U)\ge p$ and $\mu_M(U)<\mu(U)/2$, the quotient exceeds $\sqrt p/2$. With $\rho=\sqrt p/2$ and \eqref{eq:growth} the probability is at most $4N^{2K}(51M)^{6K}e^{-pM/16}$, which is below $1/N$ when $M\ge(C/p)K\log(N/p)$. On the complementary event, let $F\ne G$ be $K$-sparse and take $t=\tau_p^2$, computed with their own strength. By Theorem~\ref{thm:ball} the set $U$ has measure at least $p$, so it contains at least $pM/2$ samples. The threshold is one of the parameters, so all strengths are covered at once. \qed

\subsection{Proof of Corollary~\ref{cor:rec}}
By the triangle inequality $\norm d_M\le2\sigma$ for $F$ and $\hat F$, and by Theorem~\ref{thm:sampling} $\norm d_M\ge\sqrt{p/2}\,\tau_p\norm{\hat F-F}_2$. Insert the values of $\tau_p$ given after Theorem~\ref{thm:ball}; at $p=1/(2K)$ the factor $\sqrt{2/p}$ is absorbed. \qed

\subsection{Proof of Theorem~\ref{thm:corrupt}}
By \eqref{eq:growth} and the two-sided uniform deviation inequality \cite{VC71}, with the stated $M$ all sets of the class satisfy $\abs{\mu_M(U)-\mu(U)}\le\varepsilon$ with probability at least $1-1/N$. By Theorem~\ref{thm:ball} with $p=1-\varepsilon$, at least $(1-2\varepsilon)M$ samples have $d(z_m)\ge\tau_{1-\varepsilon}\norm{\hat F-F}_2$. On the other hand, both signals agree with the data to within $\eta$ on at least $M-2(\frac12-\varepsilon)M+2>2\varepsilon M$ samples, and there $d(z_m)\le2\eta$. The two sets of samples intersect. \qed

\subsection{Proof of Theorem~\ref{thm:peel}}
Each $r_k$ is analytic in the disc, bounded by $1$, with $r_k(0)=F_k$, so its mean over $\T$ is $F_k$. By Hoeffding's inequality and a union bound over $k$, with probability at least $1-1/N$ all averages of $r_k$ over the samples are within $\epsilon=C\sqrt{\log N/M}$ of $F_k$.

Let $e_k$ be the largest error of the current samples before step $k$; $e_0\le\eta$. We show by induction that $e_k+\epsilon\le\Lambda^j(\eta+\epsilon)$ after $j$ nonzero positions. By \eqref{eq:peelcond} and $\theta<1$ this quantity is less than $\theta$ and at most $\frac12e^{-2A}$. The average $\hat a$ is within $e_k+\epsilon<\theta$ of $F_k$. If $F_k=0$ then $\abs{\hat a}<\theta$; the step is a division by $z$ and leaves the error unchanged. If $\abs{F_k}\ge2\theta$ then $\abs{\hat a}>\theta$, and the position is detected. The map $(r,f)\mapsto(r-f)/(1-\bar fr)$ is then applied at $(\hat r,\hat a)$ instead of $(r_k,F_k)$. Since $\abs{r_k}\le\tanh A\le1-e^{-2A}$, all points on the segments joining these arguments have $\abs r\le1-\frac12e^{-2A}$ and $\abs f<1$, so $\abs{1-\bar fr}\ge\frac12e^{-2A}$. The derivative in $r$ is therefore at most $4e^{4A}$ and in $f$ at most $16e^{4A}$. Hence $e_{k+1}\le4e^{4A}e_k+16e^{4A}(e_k+\epsilon)$ and $e_{k+1}+\epsilon\le21e^{4A}(e_k+\epsilon)$. \qed

\section{The rotation case}\label{sec:su2}
Here $F_k\in\C$ is arbitrary, the data are the matrices
\begin{equation}\label{eq:su2}
 T_F(z)=\prod_{k=0}^{N-1}\frac{1}{\sqrt{1+\abs{F_k}^2}}\begin{pmatrix}1&F_kz^k\\-\overline{F_k}z^{-k}&1\end{pmatrix}
 =\begin{pmatrix}a&b\\-\bar b&\bar a\end{pmatrix},
\end{equation}
$A(F)=\sum_k\abs{F_k}$, and $d(z)=\norm{T_F(z)-T_G(z)}$ in operator norm. This describes composite spin pulses and quantum signal processing \cite{LC17,AMT23}. The method of hybrids carries over.

\begin{theorem}\label{thm:su2}
Let $\beta=\log(1+e^{2A})$, $\omega=\min\{s,2^K-1\}$ and $E=2K\beta+(\omega+\frac12)\log2$. For $K$-sparse $F\ne G$, $\int_\T\log d\dd\ge\log\norm h_1-E$, and for $0<p<1$ we have $\mu\{d\ge\tau_p\norm h_1\}\ge p$ with
\[
 \tau_p=\exp\Bigl(-\min\Bigl\{\frac{E}{1-p},\ \frac{\beta}{p}\bigl[(1-p)^{-2K}-1\bigr]\Bigr\}\Bigr).
\]
Theorem~\ref{thm:sampling}, the first bound of Corollary~\ref{cor:rec} and Theorem~\ref{thm:corrupt} hold with this $\tau_p$.
\end{theorem}
So with $CK\log N$ samples the amplification is at most $\exp(C(A+1)K+C\omega)$, and with $CK^2\log N$ samples at most $\exp(C(A+1)K)$.
The proof is in Appendix~\ref{app:su2}. An analogue of Theorem~\ref{thm:full} for $\SUt$ is open. The counterexamples of \cite{AMO26}, which use the entry $b$ alone as data, suggest that its constant would have to depend on the strength.

\section{A practical decoder}\label{sec:decoder}

The theorems on random samples concern information, not computation, and the constants in Theorem~\ref{thm:peel} are impractical. We therefore tested a search decoder. It has no guarantee. The theorems cover complex sequences; \emph{all simulations below use real sequences with $K$ known}, unless stated.

\paragraph{Loss.}
Misfit is measured in the hyperbolic metric of the disc:
\[
 \mathcal L(\hat F)=-\frac1M\sum_m\log\bigl(1-\rho_m^2\bigr),\qquad \rho_m=\frac{\abs{r_{\hat F}(z_m)-y_m}}{\abs{1-\overline{y_m}\,r_{\hat F}(z_m)}} .
\]
Adding or removing a correct front layer is an isometry of this metric. So once the first layers are right, the misfit is the hyperbolic size of what remains, whose mean over the circle is $-\sum\log(1-\abs{F_k}^2)$ over the remaining layers by Jensen's formula. In the ordinary metric, strong front echoes hide what lies behind them. With noise of root-mean-square size $\sigma$ per sample we use $\rho_m^2=\abs{r-y}^2/(\abs{1-\bar yr}^2+\sigma^2)$ in a first stage and the ordinary likelihood in a second.

\paragraph{Search.}
Start greedily. Then repeatedly remove one or two reflectors, refit the others by damped Gauss--Newton steps, reinsert at positions drawn with probability increasing in the predicted gain, refit, and accept by an annealing rule. Shifts of all reflectors behind a point and changes of sign are also proposed. $K$ is given.

\paragraph{Simulations.}
Real sequences with $K=8$ reflectors at random among $N=128$ positions, random signs, and moduli within $30\%$ of a nominal strength (capped at $0.97$). Frequencies are uniform on the upper half circle, which is equivalent for real sequences.

\begin{figure}[t]
\centering\includegraphics[width=\linewidth]{figures/recovery_vs_samples.png}
\caption{Recovery against the number of random frequencies. (a) Simulated noiseless data, real sequences, $K=8$ given, 16 instances per point, at most 6\,s each; exact means relative error below $10^{-6}$. (b) Measured microstrip line with three steps, 20 random draws from each end; a trial counts if every position is within 6\,mm and every strength within 0.1 of the design.}
\label{fig:rec}
\end{figure}

Figure~\ref{fig:rec}(a) shows that up to strength $0.6$ the number of samples needed does not grow with strength: at $M=16$ recovery is exact in 16, 14 and 16 of 16 instances at strengths $0.2$, $0.4$ and $0.6$. At $0.8$ and above the search usually fails; no run fitted the data exactly with a wrong signal. The loss matters: with the ordinary squared loss, $M=28$ and strength $0.6$, recovery drops from 16 to 3 of 16.

\begin{table}[t]
\centering
\caption{Noisy data, real sequences, $N=128$, $K=8$ given, $M=28$: instances out of 24 with every position right. Up to 6 restarts, and up to 20 for strengths $0.7$ and $0.8$. A dash means not run.}
\label{tab:noise}
\begin{tabular}{lccccc}
\toprule
 & \multicolumn{5}{c}{Nominal strength}\\
Noise $\sigma$ & 0.2 & 0.4 & 0.6 & 0.7 & 0.8\\
\midrule
0.003 & -- & -- & -- & 21 & 9\\
0.01 & 24 & 24 & 24 & -- & --\\
0.03 & 24 & 24 & 22 & 10 & 0\\
0.1 & 24 & 24 & 11 & -- & --\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:noise} shows the price of strength. At strength $0.8$ most misses (12 of 15 at $\sigma=0.003$ and 17 of 24 at $\sigma=0.03$) fit the data at least as well as the true positions do, so no decoder relying on fit alone could avoid them. When $K$ is unknown, taking the smallest $K$ that passes a $99\%$ chi-square test ($\sigma=0.01$, $M=28$, strengths $0.4$ and $0.6$) gave the right positions in 48 of 48 instances with five reflectors and 44 of 48 with eight. The noise level must then be known.

\paragraph{Baselines.}
Table~\ref{tab:base} compares our own implementations of standard methods on the instances of Table~\ref{tab:noise}, at $\sigma=0.01$. ``Born pursuit'' is orthogonal matching pursuit on the first-order model. ``Exact pursuit'' adds one reflector at a time and refits all strengths by least squares with the exact transfer-matrix model, the model used in \cite{Jac25}. ``Iterative thresholding'' is projected gradient descent on the exact model, after \cite{Blu12}, with step-size control. All three are fast; the search decoder may use up to six restarts. Layer stripping is given $256$ equispaced frequencies instead of $28$ random ones, and keeps the eight largest coefficients.

\begin{table}[t]
\centering
\caption{Instances out of 24 with every position right; real sequences, $K=8$ given, $N=128$, $\sigma=0.01$.}
\label{tab:base}
\begin{tabular}{lcccc}
\toprule
 & & \multicolumn{3}{c}{Nominal strength}\\
Method & Frequencies & 0.2 & 0.4 & 0.6\\
\midrule
Born pursuit & 28 & 20 & 0 & 0\\
Iterative thresholding, exact model & 28 & 23 & 1 & 0\\
Exact pursuit & 28 & 20 & 7 & 0\\
Search with hyperbolic loss & 28 & 24 & 24 & 24\\
\midrule
Layer stripping & 256 & 24 & 23 & 1\\
\bottomrule
\end{tabular}
\end{table}

\section{A public measurement}\label{sec:data}

The scikit-rf project \cite{scikitrf} distributes network-analyzer measurements of a microstrip line on FR-4 with sections of widths 3, 8, 1 and 3\,mm and lengths 50, 20, 20 and 50\,mm. We used the reflection from each end between 10\,MHz and 4\,GHz at $M$ random frequencies. Loss and dispersion came from two separate uniform lines, and the connector offset from a separate shorted line. A standard microstrip formula predicts step reflections of $-0.327$, $0.547$ and $-0.269$. Three reflectors at least 8\,mm apart were fitted; their number was given.

We compare three models with the same search: the exact one; first-order echoes only; and first-order echoes with transmission loss, in which the $j$-th echo is weakened by $\prod_{i<j}(1-F_i^2)$. The third is an exact change of variables of the second, so the two find the same positions.

\begin{table}[t]
\centering
\caption{Measured three-step line: trials out of 40 with all positions right (within 6\,mm), and with both positions and strengths right (strengths within 0.1). Last column: median strength of the third step seen from the left end at $M=8$; the design value is $-0.269$.}
\label{tab:meas}
\begin{tabular}{lcccccccc}
\toprule
 & \multicolumn{3}{c}{Positions} & & \multicolumn{3}{c}{Both} & \\
Model & $M=6$ & 8 & 20 & & 6 & 8 & 20 & Third step\\
\midrule
All echoes & 35 & 38 & 40 & & 33 & 38 & 40 & $-0.270$\\
First-order, transmission loss & 8 & 26 & 32 & & 6 & 14 & 16 & $-0.167$\\
First-order only & 8 & 26 & 32 & & 0 & 0 & 0 & $-0.100$\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:meas} and Figure~\ref{fig:rec}(b) show the outcome. Transmission loss explains part of the bias of the first-order model, and higher echoes the rest. Without them the third step comes out as $-0.167$ instead of $-0.269$, which is right at the edge of our tolerance. With a tolerance of $0.15$ the model with loss succeeds in 25 of 40 trials at $M=8$, and with $0.05$ in none; the exact model succeeds in 38 of 40 in both cases. More data do not remove the bias.

\emph{Limits.} This is one device with three steps. A first version of the test fixed five reflectors in advance (two connectors and three steps). The exact and the first-order model then both used the spare reflectors as unphysical close pairs, and at large $M$ their held-out errors were nearly equal. The three-reflector version with a minimum spacing was adopted after that. Appendix~\ref{app:more} has two further tests with more steps, each with a significant restriction.

\section{Discussion}

For the full spectrum of type $\SUo$, the price of strength is now known exactly. Several questions remain.
\begin{enumerate}[leftmargin=1.6em]
\item \emph{What is the best constant in the other direction,} and is there an analogue of Theorem~\ref{thm:full} for $\SUt$, with a bound on $\sum_k\abs{F_k}$?
\item \emph{Is $\omega$ needed?} It enters only in passing from the supremum of $d$ to its geometric mean, through the number of monomials.
\begin{conjecture}
There is an absolute constant $C$ with $\int_\T\log d\dd\ge\log\norm h_2-C(A+K)$ for all $K$-sparse $F\ne G$.
\end{conjecture}
An optimizer that looked for violations, over pairs with common support of size $K\le4$ and $A\le3$, needed no $C$ above $0.87$.
\item \emph{Must the number of samples grow with the strength} if the amplification is to stay free of $K$ and $N$? The factor $e^{28A}$ in Theorem~\ref{thm:rip} comes from using a two-sided isometry where only a lower bound is needed.
\item \emph{Is there an efficient decoder at all strengths?} Theorem~\ref{thm:peel} needs a number of samples exponential in $(A+1)K$, and our search decoder has no guarantee and mostly fails at strength $0.8$.
\end{enumerate}
On the experimental side, a single measured line with six or more steps would be a stronger test.

\appendix
\section{Proof for the rotation case}\label{app:su2}
We prove Theorem~\ref{thm:su2}.

\begin{proof}
\emph{Lipschitz bound with $D=1$.} Telescoping a product of unitary matrices gives $d\le\sum_k\norm{M_k(F)-M_k(G)}$, with $M_k$ the factors in \eqref{eq:su2}. A matrix $\bigl(\begin{smallmatrix}u&v\\-\bar v&\bar u\end{smallmatrix}\bigr)$ has operator norm $(\abs u^2+\abs v^2)^{1/2}$. So the $k$-th term equals $\abs{\varphi(F_k)-\varphi(G_k)}$ with $\varphi(x)=(1,x)/\sqrt{1+\abs x^2}$, the metric projection of $(1,x)$ onto the unit ball, which is $1$-Lipschitz.

\emph{First difference with $J=e^{2A}$.} Let $F$, $G$ agree below $k$ and differ at $k$. The common factors below $k$ are unitary and may be removed. By the exponent count of Section~\ref{sec:transfer}, $z^{-k}b$ and $\bar a$ are then polynomials in $z$ with constant terms $F_k\alpha_F$ and $\alpha_F$, where $\alpha_F=\prod_{i\ge k}(1+\abs{F_i}^2)^{-1/2}\ge e^{-A}$. From
\[
 \abs{F_k-G_k}\alpha_F\le\abs{F_k\alpha_F-G_k\alpha_G}+\abs{G_k}\abs{\alpha_G-\alpha_F}
\]
and $\abs{G_k}\le A$, one of the two differences of constant terms is at least $\abs{F_k-G_k}e^{-A}/(1+A)\ge\abs{F_k-G_k}e^{-2A}$. The corresponding difference of polynomials is at most $d$ on $\T$, and Jensen's inequality gives $\int\log d\dd\ge\log(\abs{F_k-G_k}/J)$. For the hybrids of Section~\ref{sec:hybrid}, after removing the common factors only entries of $F$ or only entries of $G$ occur, so \eqref{eq:hyb} and \eqref{eq:jen} hold with $D=1$ and this $J$. The second term of $\tau_p$ follows as before.

\emph{Mean separation.} By \eqref{eq:hyb} and \eqref{eq:jen}, $y_j\le J X_j$ with $X_j=\sup d+S_j$. Hence $X_{j+1}\le(1+J)X_j$ and $\norm h_1\le(1+J)^{2K}\sup d$. After removing the common factors below $k_1$, the entries $z^{-k_1}\Delta b$ and $\Delta\bar a$ of the difference are polynomials of degree at most $s$ with at most $2^K$ terms. One of them, $P$, satisfies $\sup d\le\sqrt2\sup\abs P$, and $\abs P\le d$. Lemma~\ref{lem:mahler} gives $\int\log d\dd\ge\log\sup d-(\omega+\frac12)\log2$. The first term of $\tau_p$ follows by Markov's inequality, since $d\le\norm h_1$.

\emph{Counting.} The first row of $T_F$ is a unit vector, so $d^2=2-2\RE(a_F\bar a_G+b_F\bar b_G)$. The square roots in \eqref{eq:su2} enter only through a common factor $\nu=\prod_k(1+\abs{F_k}^2)^{-1/2}(1+\abs{G_k}^2)^{-1/2}$. Treat $\nu$ as the spare real parameter, and in the condition $d^2\ge t\norm h_1^2$ use the product $t\norm h_1^2$ itself as the free positive parameter in place of $t$, since $\norm h_1$ is not a polynomial. This only enlarges the class, and \eqref{eq:growth} holds.
\end{proof}

\section{Two further tests with more steps}\label{app:more}
\emph{Longer lines, joined by calculation.} We cascaded the measured two-port response of the board of Section~\ref{sec:data} with itself, in both orientations. This is what an analyzer would read on boards joined by ideal adapters; it is \emph{not} a new measurement. For six steps, every step was right in 18 and 16 of 20 trials at $M=20$ for the two orders, and in 20 and 17 at $M=30$. For nine steps the best count was 8 of 20. A first run with a coarser position grid and fewer restarts did worse (2 to 11 of 16 for six steps); the grid was then refined and new random draws were used.

\emph{A measured line with ten steps, transmission only.} Girich et al.\ \cite{Gir24} publish the measured transmission magnitude, 9 to 18.5\,GHz, of a microstrip with five equal cells, each a wide and a narrow section: ten steps of strength $0.443$ by the same type of formula. We fitted a periodic line with unknown number of cells (2 to 8), step strength, two lengths, and a loss linear in frequency, at 93 frequencies across the band. With all echoes the fit finds five cells and strength $0.444$ (error $0.92$\,dB). With first-order reflections in a saturating formula it finds three cells and strength $0.597$ (error $1.60$\,dB). With 12 to 24 random frequencies the full model is right in only 8 or 9 of 20 trials, and if all ten steps may vary independently, magnitude data do not determine them. So this supports the exact model but does not test the theorems, which concern complex data.

\end{document}